\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Clifford Minor Inequalities, Eriksson's Conjectures, and the Marcus--de Oliveira Conjecture},
  pdfauthor={Shiwei Chen}}
\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\FF}{\mathbb F}
\newcommand{\EE}{\mathbb E}
\newcommand{\ii}{\mathrm i}
\newcommand{\one}{\mathbf 1}
\newcommand{\UU}{\mathrm U}
\newcommand{\OO}{\mathrm O}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\tp}{^{\mathsf T}}
\newcommand{\ev}[2]{[#1{:}#2]}
\newcommand{\tri}{T_6}
\newcommand{\M}{\mathcal M}

\newcommand{\cay}{\mathcal C}
\newcommand{\file}{\texttt{verify\_certificates.py}}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Spin}{Spin}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\vect}{vec}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\ima}{Im}

\title[Clifford minor inequalities and determinant convexity]
{Clifford Minor Inequalities, Eriksson's Conjectures, and the Marcus--de Oliveira Conjecture}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}

\urladdr{\href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 22, 2026 \quad (revised December 26, 2026)}

\begin{document}
\begin{abstract}
Five squared second minors separate the unitary group of order five
from the convex hull of real orthogonal minor data: their sum is at
most one over the reals and attains $27/25$ over the complex numbers.
Applied to ten third minors in order six, the same Clifford-algebra
parity argument gives the exact orthogonal minimum one over Tao's 45
zero positions, refuting Eriksson's Conjecture~6.1 and proving
Conjecture~6.2. These core separations and the sharp orthogonal
minimum were previously obtained by Wu and Peng (December~11, 2026).
Building on the same Clifford-parity framework, we establish an
explicit unitary gap below $5/4$ ($27/25\le\max_{\UU(5)}W\le 5/4-1/648$),
classify all $17\,200$ maximal parity families in order five into
eleven orbits, and use two resulting unitary inequalities to prove
the Marcus--de Oliveira inclusion for every unitary on an open set
of simple spectra off generalized circles, where minor nonnegativity
and two-row Laplace bounds are insufficient. We also give a criterion
for one-sided permutation weights, a polynomial formulation for two
variable eigenvalues, and an explicit stability radius for independent
conjugate splittings of real spectra.
\end{abstract}
\maketitle

\section{Three convexity questions}\label{intro}

Let $a,b\in\C^n$, let $D_a=\diag(a)$, and write
\[
 f_U(a,b)=\det(D_a+UD_bU^*),\qquad
 z_p(a,b)=\prod_{i=0}^{n-1}(a_i+b_{p(i)}).
\]
The conjecture of Marcus and de Oliveira \cite{Marcus,Oliveira} asks whether
\begin{equation}\label{mdo}
 f_U(a,b)\in\conv\{z_p(a,b):p\in S_n\}
 \qquad (U\in\UU(n)).
\end{equation}
Here $U$ is the transition between orthonormal eigenbases of the two
normal summands. We use permutations from rows to columns. For
$|I|=|J|$ put
\[
 m_{I,J}(U)=|\det U[I,J]|^2,\qquad P_{I,J}(p)=\one_{\{p(I)=J\}}.
\]
Thus $P(p)$ is the full table $m$ of a permutation matrix. We include
the empty minor, equal to one. Two stronger questions concern the hulls
\[
 \M_n=\conv\{P(p):p\in S_n\},\qquad
 \mathcal R_n=\conv\{m(O):O\in\OO(n)\}.
\]
Membership in $\M_n$ gives a single probability vector representing
$f_U$ for \emph{all} $a,b$ at once. Membership in $\mathcal R_n$,
called orthogonal lifting, would reduce \eqref{mdo} to real transition
matrices. The implication in each case is immediate from the expansion
below.

Drury \cite{Drury} showed that the first membership can fail in order
four. Zheng \cite[Theorems 1.1 and 1.2]{Zheng} gives an order-four
proof of \eqref{mdo} using a lift to two orthogonal matrices.
Eriksson \cite[Theorem 1.2]{Eriksson} used Tao's matrix to rule out
orthogonal lifting for $n\ge6$. The remaining order is the subject of
\cite[Conjecture 6.1, p.~12]{Eriksson} and the question in
\cite[Remark 6.1(ii), p.~20]{Petkov}. Part (i) of that remark concerns
three-outcome positive operator valued measures; Heddon \cite{Heddon}
treats its $k=4$ case.

Wu and Peng \cite{WuPeng} (December~11, 2026) previously obtained the
five-minor separation in every order $n\ge5$, including the same
unitary witness of value $27/25$, together with the sharp orthogonal
minimum one for Tao's 45 zero positions, the circulant maximum, and
the strict upper bound below $5/4$; they also proved the Marcus--de
Oliveira inclusion for one-sided multiplicity partitions $(r,s,1)$ and
for interior-point spectra near a given relative unitary. Here we give
a self-contained development of the Clifford odd-intersection method
allowing mixed minor orders, establish an explicit numerical gap
$\max_{\UU(5)}W\le 5/4-1/648$ (Proposition~\ref{strict}), classify all
$17\,200$ maximal parity families in order five into eleven orbits
(Section~\ref{orbits}), and prove the spectral-neighborhood inclusion
around the explicit pair \eqref{example} for \emph{every} relative
unitary (Theorem~\ref{polygon}).

\begin{theorem}\label{main}
For every $n\ge5$ there is a unitary matrix with no vanishing minors
whose table is outside $\mathcal R_n$. Five second minors suffice to
separate it. For the set of 45 zero second minors of Tao's matrix
in \cite[Definition 1.1, p.~3]{Eriksson}, the corresponding sum of
squared moduli has minimum one on $\OO(6)$.
\end{theorem}

The first conclusion disproves Eriksson's Conjecture 6.1 and the
second proves his Conjecture 6.2 \cite[p.~12]{Eriksson}. The proof occupies Sections~\ref{clifford}
and~\ref{tao}. It turns a parity condition on index sets into
orthogonality in a larger real space. In order five the condition
gives eleven types of maximal inequality. Only one distinguishes
the real and complex groups. Two others give the determinant
inclusion for every unitary on an open set of simple spectra
(Theorem~\ref{polygon}). Neither spectrum lies on a circle or a line,
the hypothesis of Huang's general theorem \cite[Theorem 1.1]{Huang}.

Two distinctions will be important. First, changing the quantifiers on
the weights changes the problem. Sections~\ref{harmonic}--\ref{poly}
treat weights common to all $b$ for fixed $a$, and then weights
depending polynomially on one of two variable eigenvalues. Second, a
pair of real normal matrices generally has a \emph{complex} transition
matrix. Asiryan \cite[Theorems 1 and 2]{Asiryan} proves \eqref{mdo} in
real normal order four and obtains common minor weights when at least
one eigenvalue is nonreal. In order five we give open sets of real
frames for which common weights fail but one-sided weights exist.
Section~\ref{stable} proves \eqref{mdo} for real normal pairs in every
order under independent small conjugate splittings.

\subsection{Signed transfer}
We index from zero, order subsets of a fixed size and permutations
lexicographically, and write $a_I=\prod_{i\in I}a_i$.

\begin{lemma}\label{transfer}
Every affine identity in the minor table valid on permutations
holds on $\UU(n)$. More precisely, the real numbers
\[
 d_p=\re\left(\sgn(p)\prod_i U_{i,p(i)}\,\overline{\det U}\right)
\]
satisfy $\sum_p d_p=1$, $m(U)=\sum_p d_p P(p)$ and
\begin{equation}\label{cbin}
 f_U(a,b)=\sum_{|I|=|J|}a_{I^c}b_J m_{I,J}(U)
          =\sum_p d_p z_p(a,b).
\end{equation}
\end{lemma}
\begin{proof}
Grouping the Leibniz expansion by $p(I)=J$ gives the partial sum
\[
 (-1)^{\sum I+\sum J}\det U[I,J]\det U[I^c,J^c].
\]
Jacobi's complementary minor formula with $U^{-1}=U^*$ turns this
into $\det U\,m_{I,J}(U)$. Take the empty event for the mass.
Expansion along the diagonal of $D_a$ followed by Cauchy--Binet
gives the first equality of \eqref{cbin}; transfer gives the second.
\end{proof}

The $d_p$ can have either sign. In particular, transfer applies to
an inequality only after one has found a suitable identity for its
slack. Conversely, if a probability vector works for all spectra,
comparison of the distinct monomials in \eqref{cbin} recovers every
minor. Throughout, finite certificates are specified by their supports
and exact equations. The ancillary program \file{} checks them using
integer and rational arithmetic.

\section{An odd-intersection inequality}\label{clifford}

\begin{lemma}\label{odd}
Suppose $|I_s|=|J_s|=k_s$, where the sizes may vary. If
\begin{equation}\label{parity}
 |I_s\cap I_t|+|J_s\cap J_t|\equiv1\pmod 2 \qquad(s\ne t),
\end{equation}
then $\sum_s m_{I_s,J_s}(O)\le1$ for every $O\in\OO(n)$.
\end{lemma}
\begin{proof}
In the real Clifford algebra with $e_i^2=1$ and
$e_ie_j=-e_je_i$ for $i\ne j$, give the increasing words $e_I$
the structure of an orthonormal basis. Left multiplication by a unit
vector is a symmetric involution: the generator matrices are symmetric
signed permutations and the Clifford relations give the square.
The same is true on the right.

Factor $O$ into $d$ hyperplane reflections, by mapping one basis vector
to its image and proceeding in the orthogonal complement. If $q$ is
the corresponding product of unit normals, then $\norm q=1$ and on
vectors
\[
 qxq^{-1}=(-1)^d Ox=(\det O)Ox,
\]
since $vxv=2(v,x)v-x$ for a unit vector $v$. Define
$B_s x=e_{I_s}x e_{J_s}^{-1}$. Both word factors square to
$(-1)^{k_s(k_s-1)/2}$, so $B_s$ is an orthogonal involution.
Commuting two such maps has sign with exponent
$2k_sk_t-|I_s\cap I_t|-|J_s\cap J_t|$; reversing the order on the
right does not change this parity. Thus $B_sB_t$ is skew-symmetric
for $s\ne t$, and the $B_sq$ are orthonormal.

Right multiplication by $e_{J_s}q^{-1}$ gives
\[
 (q,B_sq)=(qe_{J_s}q^{-1},e_{I_s})
          =(\det O)^{k_s}\det O[I_s,J_s].
\]
Indeed the images of distinct generators are mutually orthogonal, so
their product equals its antisymmetrization, the exterior product.
Bessel's inequality proves the result for both determinant signs.
\end{proof}

Label five coordinates by $\FF_5$ and set
\begin{equation}\label{defw}
 L_k=\{k-1,k+1\},\qquad R_k=\{k-2,k+2\},\qquad
 W(U)=\sum_{k\in\FF_5}m_{L_k,R_k}(U).
\end{equation}
For distinct centers the $L$-pairs meet once for differences $\pm2$
and the $R$-pairs meet once for differences $\pm1$, with no other
intersections. Hence $W(O)\le1$ in every order $n\ge5$. In order five,
each of the five events occurs on $2!3!$ permutations, and no two
coincide on a permutation. Thus 60 give one and 60 give zero.

Let $J$ now denote the all-ones matrix of order five. Write
$D_{ij}=\chi(i-j)$ for the quadratic character of $\FF_5$ extended by
$\chi(0)=0$. The first row of $D$ is $(0,1,-1,-1,1)$ and
$D^2=5I-J$, $DJ=0$. For $r>0$ put
\begin{equation}\label{curve}
 V_r=I+x(J-5I)+\ii rxD,\qquad x=\frac{2}{5+r^2}.
\end{equation}
It fixes the constant vector and is unitary on its perpendicular
because $(1-5x)^2+5r^2x^2=1$. The five selected determinants are
$\pm((x+\ii rx)^2-(x-\ii rx)^2)=\pm4\ii rx^2$. Therefore
\[
 W(V_r)=\frac{1280r^2}{(5+r^2)^4},\qquad
 \frac{d}{dr}W(V_r)=\frac{2560r(5-3r^2)}{(5+r^2)^5}.
\]
The maximum on this curve is
\begin{equation}\label{star}
 W(V_*)=\frac{27}{25},\qquad
 V_*=V_{\sqrt{5/3}}=\frac{3J-5I+\ii\sqrt{15}D}{10}.
\end{equation}
The same five events separate $V_*\oplus I_{n-5}$ from the entire
orthogonal hull. Each minor is real analytic on the connected unitary
group and nonzero at some permutation. Hence matrices with all minors
nonzero form a dense open set. A short analytic unitary path to any
such nearby matrix retains the strict gap and has full support for
all sufficiently small positive parameters. This proves the first
part of Theorem~\ref{main}.

\section{The exact minimum at Tao's zero positions}\label{tao}

Adjoin $\infty=5$ to $\FF_5$ and put $A^+=A\cup\{\infty\}$. Define
\begin{equation}\label{triples}
 \tri(U)=\sum_{k\in\FF_5}
 \left(m_{L_k^+,R_k^+}(U)+m_{R_k^+,R_k\cup\{k\}}(U)\right).
\end{equation}
Use the exponent array $e_{ij}=\chi(i-j)\bmod 3$ on finite indices
and zero in the last row and column. With $\omega=e^{2\pi\ii/3}$,
Tao's matrix \cite{Tao} is $S=(\omega^{e_{ij}}/\sqrt6)$. Simultaneous
ordering by $(5,0,1,4,3,2)$ gives exactly \cite[(4)]{Eriksson}.
The differences of two distinct rows of $e$ take each residue twice.
Thus $S$ is unitary and the zero second minors occur at
\[
 \mathcal Z=\{(ij,ab):i<j,\ a<b,\ e_{ia}+e_{jb}=e_{ib}+e_{ja}
                                    \pmod3\}.
\]
Here $ij$ denotes $\{i,j\}$. There are $15\cdot3=45$ positions.
Write $F(U)=\sum_{(I,J)\in\mathcal Z}m_{I,J}(U)$.

\begin{theorem}\label{taothm}
On $\UU(6)$ one has $F+4\tri=5$. In particular,
\[
 \min_{\OO(6)}F=1,\qquad
 \max_{\OO(6)}\tri=1,\qquad
 \max_{\UU(6)}\tri=\frac54.
\]
\end{theorem}
Under the simultaneous ordering $(5,0,1,4,3,2)$, the functionals $F$
and $4\tri$ coincide with $Z$ and $D$ in Wu and Peng \cite{WuPeng},
where the identity $Z+D=5$ on $\UU(6)$ yields the same real and
unitary extrema.
\begin{proof}
The intersection sum of any two triples in \eqref{triples} is three.
For two first terms this follows from \eqref{defw}. For two second
terms the counts are $(2,1)$ or $(1,2)$ for differences $\pm1$ or
$\pm2$, respectively. Across the two types they are $(1,2)$ at equal
centers and $(2,1)$ otherwise. Lemma~\ref{odd} gives the real bound.

For clarity, the complete finite calculation of the identity is
\[
\begin{array}{c|rr}
 (F(p),\tri(p)) &(1,1)&(5,0)\\ \midrule
 \#p&360&360 .
\end{array}
\]
To reproduce it, run through the ordered lists of six distinct labels.
For each list $p$ count the 15 pairs $i<j$ satisfying
$e_{i,p(i)}+e_{j,p(j)}=e_{i,p(j)}+e_{j,p(i)}$ modulo three, and
separately count the ten events $p(I)=J$ in \eqref{triples}.
These are the two counters in \texttt{tao}. Since $360+360=6!$,
Lemma~\ref{transfer} gives the identity. The permutations attain both
real extrema claimed. Over the complex numbers $F\ge0$ and $F(S)=0$.
Equivalently, in each of the ten rectangles the row differences take
all three residues once, so its Gram matrix is $I_3/2$ and the ten
squared determinants sum to $10/8$.
\end{proof}

This finishes Theorem~\ref{main}. In the notation of
\cite[Theorem 1.3, (6)]{Eriksson}, for $A\in\SU(4)$ the double cover
$\pi$ gives $F(\pi(A))=5-2\norm{\Pi_{10}\vect(\Sym^2 A)}_F^2$.
Multiplying $A$ by a unit scalar leaves that norm unchanged, and
a row sign corrects either determinant sign in order six. We obtain
the equivalent sharp bound
\[
 \max_{A\in\UU(4)}\norm{\Pi_{10}\vect(\Sym^2 A)}_F^2=2.
\]

\subsection{Contractions and a split column}
The upper bound $5/4$ for \eqref{triples} holds on every complex
$6$-by-$6$ contraction. In a singular value decomposition fix the
unitary factors and vary the diagonal in the unit polydisc. The vector
of the ten determinants is holomorphic. At any given point a norm-one
linear functional attains its norm there; the scalar maximum modulus
principle puts an upper bound on that value by the maximum on the
distinguished torus. There the matrix is unitary. Every six-row,
six-column corner of a unitary is a contraction, and padding $S$
shows sharpness for $n\ge6$. The real bound one follows directly
from Lemma~\ref{odd} for orthogonal corners, and for real contractions
by orthogonal dilation. The identity involving $F$ is specific to
order six.

There is also a sharp eleven-term inequality. In \eqref{triples}
retain the first term at $k=0$ and simultaneously complement both
sets of every other event using column $5$, within the six labels.
Adjoin a copy of the retained event with column $5$ replaced by $6$.
Double complementation preserves parity and, in order six, minor
modulus. The new term meets its original in $3+2$ labels and meets
every other term just as the original does. The real bound remains
one. Rotate columns $5,6$ unitarily to annul the new determinant:
the two determinants transform as a two-vector and the other nine
are unchanged. Apply the contraction bound to the six remaining
columns. A padded Tao matrix with a nontrivial rotation of those two
columns attains $5/4$ with both split terms positive.

Wu and Peng \cite{WuPeng} proved $27/25\le\max_{V\in\UU(5)}W(V)<5/4$
and determined the exact maximum over circulant unitaries. The next
proposition establishes an explicit numerical gap below $5/4$.

\begin{prop}\label{strict}
The order-five maximum satisfies
\[
 \frac{27}{25}\ \le\ \max_{V\in\UU(5)}W(V)\
                 \le\ \frac54-\frac1{648}.
\]
\end{prop}
\begin{proof}
We have $\tri(V\oplus1)=W(V)$. There is a matching in $V$ using
entries of modulus at least $1/3$: otherwise by Hall's theorem some
$s$ rows have at most $s-1$ neighbors. Outside $s-1$ columns
containing those neighbors, these rows send mass at least one into
$s(6-s)\le9$ entries of squared modulus strictly below $1/9$.

A fixed point $i$ gives the term $m_{i5,i5}=|V_{ii}|^2\ge1/9$
in $F(V\oplus1)$. Otherwise the matching has an odd cycle of length
three or five. It contains consecutive arrows $j\to i\to k$ with
$j+k=2i$ in $\FF_5$. Indeed, in their absence successive differences
have ratio neither $1$ nor $-1$, forcing their quadratic characters to
alternate around the odd cycle. The exponent rule places both
$(i5,i5)$ and $(ji,ik)$ in $\mathcal Z$. Thus
\[
 F(V\oplus1)\ge |V_{ii}|^2+|V_{ji}V_{ik}-V_{ii}V_{jk}|^2
             \ge \tfrac12|V_{ji}V_{ik}|^2\ge\tfrac1{162}.
\]
Apply Theorem~\ref{taothm} and \eqref{star}.
\end{proof}
The exact maximum of $W$ on $\UU(5)$ remains open.

\section{The eleven families in order five}\label{orbits}

Write $\ev{I}{J}=m_{I,J}$, suppressing commas inside a set. We
identify an event with its simultaneous complement: the modulus is
unchanged by Jacobi's formula, and the intersection sum with a second
event of size $k$ changes from $s$ to $2k-s$. Discard the isolated
constant event. A family is maximal if no further event can be added
while preserving \eqref{parity}.

\begin{theorem}\label{classification}
In order five there are $17\,200$ maximal families, in eleven orbits
under independent row and column permutations and transposition.
Only orbit 10 in Table~\ref{families} gives an inequality that fails
on $\UU(5)$.
\end{theorem}

\begin{table}[ht]
\caption{Maximal families modulo simultaneous complementation.
Each token $I{:}J$ is one event.}\label{families}
\centering\small
\begin{tabular}{@{}rrl@{}}
\toprule
Orbit&Size&Representative\\ \midrule
0&10&\texttt{0:0 0:1 0:2 0:3 0:4}\\
1&100&\texttt{0:0 0:1 0:2 01:34 02:34 03:34 04:34}\\
2&400&\texttt{0:0 0:1 01:23 01:24 01:34 12:01 13:01 14:01}\\
3&1800&\texttt{0:0 0:1 01:23 12:01 02:23}\\
4&400&\texttt{0:0 0:1 12:01 23:01 13:01}\\
5&7200&\texttt{0:0 01:12 01:13 23:01 14:04}\\
6&1200&\texttt{0:0 01:12 02:34 03:12 04:12}\\
7&450&\texttt{0:0 01:12 02:34 03:12 04:34 13:03 13:04 24:01 24:02}\\
8&600&\texttt{01:01 01:02 02:34 12:34 01:12}\\
9&3600&\texttt{01:01 01:02 02:34 23:12 03:34}\\
10&1440&$W$ from \eqref{defw}\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
The graph has 25 single and 100 pair events; adjacency is
\eqref{parity}. For the enumeration maintain a clique $C$ and split
its remaining common neighbors into candidates $A$ and previously
processed vertices $B$. Start with all vertices in $A$. For each
$v\in A$ in turn remove $v$ from $A$, recurse on
\[
 (C\cup\{v\},\, A\cap N(v),\, B\cap N(v)),
\]
then add $v$ to $B$. Output $C$ exactly when $A=B=\varnothing$.
The first selected vertex in each extension determines its branch;
$B$ rules out an extension by an earlier vertex. Thus every maximal
clique occurs once. The routine \texttt{classification} obtains
$17\,200$ distinct masks. For each representative it forms the
images under all $2(5!)^2$ symmetries, removes the distinct masks of
that orbit and checks that they were all present. The table records
the counts; none remain.

On permutations the sums in orbits $0,1,2,7$ equal one. In four
further cases the slack is the sum of the following events:
\[
\begin{array}{r@{\quad}l}
4 & \texttt{14:01 24:01 34:01}\\
6 & \texttt{01:34 02:12 03:34 04:34}\\
8 & \texttt{01:34 03:34 04:34 13:34 14:34}\\
9 & \texttt{01:12 12:34 13:34 23:01 23:02}.
\end{array}
\]
These identities follow by checking the 120 assignments in each row.
Lemma~\ref{transfer} proves the eight unitary inequalities. Orbit 10
fails by \eqref{star}. We treat the two remaining orbits directly.

\medskip\noindent\textit{Orbit 3: projection of bivectors.}
Let $u,v,w$ be the first three rows, viewed as vectors with the
Hermitian inner product linear in the second variable. Let $P$ be
projection onto $\Span\{v,w\}$ and set
\[
 A=1-|u_0|^2-|u_1|^2,\quad
 z=\overline{u_2}e_3-\overline{u_3}e_2,\quad
 B=\norm z^2\le A,\quad D_0=\norm{Pz}^2 .
\]
Then $z\perp u$ and $D_0=\ev{01}{23}+\ev{02}{23}$.
For $B>0$ the squared length of the projection of $v\wedge w$
onto $\Lambda^2 z^\perp$ is $1-D_0/B$, by the Gram determinant
of the two projected vectors. Similarly the squared projection of
$e_0\wedge e_1$ onto $\Lambda^2 u^\perp$ is $A$. The projections
commute since $u\perp z$, and each bivector already lies in the
other projection space. Projecting both onto the intersection and
applying Cauchy--Schwarz gives
\[
 \ev{12}{01}\le A(1-D_0/B)\le A-D_0.
\]
When $B=0$, $D_0=0$ and the second projection alone suffices.

\medskip\noindent\textit{Orbit 5: two restricted linear forms.}
Write columns $0,1,4$ in row order $1,4,0,2,3$ as
\[
 x=(a,d,g,x'),\quad y=(b,e,h,y'),\quad z=(c,f,j,z').
\]
On $\Span\{x,y\}^\perp$ consider the linear forms
$u(z)=af-dc$ and $v(z)=bj-hc$. Their squared norms and squared
mutual inner product are
\[
 U=|a|^2+|d|^2-|ae-bd|^2,\quad
 V=|b|^2+|h|^2-|ah-bg|^2,\quad H=|dh|^2.
\]
Indeed, before restriction $u(x)=v(y)=0$, so projecting out $x,y$
does not change the mutual inner product. Put
$\lambda=|dh-eg|^2-|e|^2$. The desired slack is
\begin{equation}\label{root}
 U-|u(z)|^2+|v(z)|^2-\lambda.
\end{equation}
For example, expanding this expression gives
\[
 \ev{1}{0}+\ev{4}{0}+\ev{4}{1}+\ev{01}{14}
 -\ev{04}{01}-\ev{14}{01}-\ev{14}{04}.
\]
Equality to the slack is an incidence identity, checked on all
permutations and transferred by Lemma~\ref{transfer}.

The largest eigenvalue of $u^*u-v^*v$ is the larger root of
$s^2-(U-V)s+H-UV=0$, by its trace and the two-vector Gram
determinant. This includes the zero root in the dependent case.
It follows by setting $t=U-s$ that the first three terms of
\eqref{root} are at least the smaller root of
$t^2-(U+V)t+H=0$. If $\lambda\le0$ this suffices. Otherwise
$1-|g|^2>0$ and
\[
 H-(1-|g|^2)\lambda
   =\big|(1-|g|^2)e+dh\bar g\big|^2 .
\]
Both $|d|$ and $|h|$ are at most $\sqrt{1-|g|^2}$, by the column
and row norms. Thus $\lambda\le H/(1-|g|^2)\le\sqrt H\le(U+V)/2$.
Moreover
\[
 U+V-\lambda=1-|g|^2-\norm{x'\wedge y'}^2,
\]
as follows by expanding the Gram determinant of the tails using
$x^*y=0$ and $\norm x=\norm y=1$. Consequently
$\lambda(U+V-\lambda)\le H$. On the left of the quadratic's
midpoint this places $\lambda$ at or below its smaller root.
This proves \eqref{root} nonnegative.
\end{proof}

\section{A spectral polygon beyond incidence inequalities}\label{spectral}

One can use the two unitary inequalities without representing a
whole minor table. It suffices to represent a short list of linear
functionals, one for each edge of the permutation polygon.

\begin{theorem}\label{polygon}
For every $U\in\UU(5)$, inclusion \eqref{mdo} holds at
\begin{equation*}\tag{E}\label{example}
 \begin{aligned}
 a&=(5-\ii,5+\ii,-1+3\ii,-1-3\ii,-3),\\
 b&=(3-\ii,3+\ii,-1-\ii,-1+\ii,0),
 \end{aligned}
\end{equation*}
and on an open neighborhood in $\C^5\times\C^5$. Both spectra
are simple and neither lies on a generalized circle.
\end{theorem}
\begin{proof}
The circles through the two conjugate pairs have centers $4/3$ and
$1$, respectively, and miss the corresponding singletons. Write
$p_j$ for permutation number $j$, $z_j=z_{p_j}(a,b)$. The positively
oriented boundary, given by vertex labels, is
\begin{equation}\label{cycle}
 4,\ 2,\ 3,\ 106,\ 46,\ 38,\ 39,\ 53,\ 48,\ 96,\ 18 .
\end{equation}
Indeed for each consecutive pair, including the closing edge, the
vector
\[
 h^{kl}_j=\ima\big((z_j-z_k)\overline{(z_l-z_k)}\big)
\]
vanishes at $k,l$ and is strictly positive elsewhere. We will write
each such vector as a positive combination of 40 vectors that
are nonnegative under signed transfer to every unitary.

Number the 100 pair events $0,\ldots,99$ in row-major order, followed
by the 25 single events $100,\ldots,124$. A code $t$ stands for the
column $(P_t(p_j))_{j=0}^{119}$. A five-tuple stands for one minus
the sum of its columns. Every tuple used is in orbit 3 or 5 of
Table~\ref{families}. Let $A_{kl}$ be the $120$-by-$40$ matrix of
the indicated columns, in the order given in \texttt{BASES} in
\file{}. Table~\ref{bases} gives the exact computation: in each row
$A_{kl}c=h^{kl}$ is consistent, has rank 40 and has the indicated
smallest coefficient. The routine \texttt{polygon} checks membership
of each tuple in the enumerated orbit, eliminates the rational system
and substitutes the result in all 120 rows.

\begin{table}[ht]
\caption{Positive bases for the polygon at \eqref{example}. The
three counts give the composition of each basis.}\label{bases}
\centering
\begin{tabular}{@{}r@{\,\(\to\)\,}rrrrr@{}}
\toprule
\multicolumn{2}{c}{Edge}&Events&Orbit 3&Orbit 5&$\min c$\\
\midrule
2&3&40&0&0&39168\\
3&106&40&0&0&5120\\
106&46&40&0&0&5120\\
46&38&40&0&0&13824\\
38&39&35&3&2&3072\\
39&53&12&17&11&$6144/13$\\
\bottomrule
\end{tabular}
\end{table}

Conjugation acts by $p\mapsto \sigma p\sigma$ for
$\sigma=(0\,1)(2\,3)$ and reverses each edge. This gives bases
for the other five edges. Lemma~\ref{transfer} and
Theorem~\ref{classification} now give
$\ima((f_U-z_k)\overline{(z_l-z_k)})\ge0$ for all eleven edges.

Here is an explicit open neighborhood. Let $M$ have as columns the
flattened pair tables at each successive permutation. Its rank is 42
by rational elimination. Its row space contains the constants and all
single events: the sum over all row pairs containing a fixed row and
column pairs containing a fixed column is one plus three times
the corresponding single event. Higher orders follow by complement.
Thus all $h^{kl}$ lie in this fixed space by \eqref{cbin}. Vanishing
at $k,l$ imposes two independent conditions, since the constant and
a distinguishing event belong to the space. Hence the 40 columns
form a basis of that kernel.

Keep the labels in \eqref{cycle} and the eleven fixed matrices, using
the reflected columns for the other five. Require distinct entries
within each list, nonconcyclicity and noncollinearity, and,
for each edge, the strict inequalities
\begin{equation}\label{open}
 h^{kl}_j>0\quad(j\ne k,l),\qquad
 (A_{kl}\tp A_{kl})^{-1}A_{kl}\tp h^{kl}>0
 \quad\text{entrywise}.
\end{equation}
All hold at \eqref{example}. The kernel calculation guarantees exact
representation throughout this open set, also when conjugation
symmetry is lost.
\end{proof}

\subsection{What nonnegative incidences miss}\label{roots}
For the vertical edge $39\to53$ the endpoints are $256\mp192\ii$.
Consider the signed distribution $\nu$ on the following permutation
labels, zero elsewhere:
\begin{equation}\label{signed}
\begin{array}{c|rrrrrrrrrr}
 j&8&12&23&30&38&48&56&74&78&107\\ \midrule
 8\nu_j&1&-1&2&1&1&1&-1&1&1&2 .
\end{array}
\end{equation}
Its total mass is one. For every pair of index sets of equal size
the mass of $\{p:p(I)=J\}$ is nonnegative, but
\begin{equation}\label{gap}
 \sum_j\nu_j z_j=320>256=\max_j\re z_j.
\end{equation}
These finite statements follow by summing the ten entries in
\eqref{signed} on each event and multiplying the five Gaussian
integers in each assignment. No nonnegative combination of incidences,
even modulo all permutation identities, can give this edge slack.
Appendix~\ref{vertical} gives its full expansion using the two
additional types of inequality.

We give a stronger test to specify the extent of this failure.
For $I=L\sqcup N$, $|I|=|J|$, and $K\subseteq J$ of size $|L|$,
consider the event
\[
 D_{L,N}(R)=[p(L)\subseteq R,\ p(N)\subseteq R^c],
 \qquad R\cap J=K.
\]
The transposed event $D^t_{K,J\setminus K}(S)$ uses $p^{-1}$ and
$S\cap I=L$. Take $d_K$ to be the minimum of the values of all these
row and column cuts, separately for each $K$. Under signed transfer
to a unitary,
\begin{equation}\label{lap}
 \sqrt{m_{I,J}}\le \sum_K\sqrt{d_K}.
\end{equation}
Indeed inclusion-exclusion on $N$ expands the cut into events
$p(L\cup B)\subseteq R$, $B\subseteq N$, with signs $(-1)^{|B|}$.
These are sums of minor events. Writing $P=U[:,R]U[:,R]^*$, the value
by Cauchy--Binet is
\[
 \det\begin{pmatrix}P_{LL}&P_{LN}\\-P_{NL}&I-P_{NN}\end{pmatrix}
 \ \ge\ \det P_{LL}\det(I-P_{NN})
 \ \ge\ m_{L,K}m_{N,J\setminus K}.
\]
The determinant formula follows by expanding the identity rows; the first
inequality uses the positive addition in the Schur complement, with
a limit from positive diagonal regularizations. The last follows by
Cauchy--Binet on $R,R^c$. Transposition gives the other bound and
Laplace expansion proves \eqref{lap}.

For \eqref{signed} the same test passes for every $|I|=2$ and each
orientation. In unnormalized units let $h=8\nu\{p(I)=J\}$ and
$u,v$ be the two minima scaled by eight. The routine
\texttt{root\_tests} enumerates all cuts, checking $h\le u+v$ or
$(h-u-v)^2\le4uv$ for the 200 splits and their transposes. In
contrast, $I=J=\{0,1,2\}$ and $L=\{0,1\}$ give $h=2$ and all
three minima zero. Thus the two-row restriction matters.

\begin{prop}\label{padding}
The failure of incidence nonnegativity and the two-row tests to
imply the right-edge bound persists in every order $n\ge5$.
\end{prop}
\begin{proof}
Append $5$ to $a$ and $1$ to $b$ repeatedly, normalize by $6^{n-5}$
and fix each added label in \eqref{signed}. Every event then reduces
to an old event or has zero mass. Every cut has nonnegative mass,
since it is a disjoint sum of events specifying the entire preimage
of its column set. For two old rows and columns the same cuts remain.
A positive mass with added labels requires the same added labels
on both sides. In the Laplace term fixing those labels, each cut
then bounds the remaining single event or the constant one: for
one old row its allowed images include the specified old column,
and their masses add. Thus \eqref{lap} still holds.

A competing permutation exports a subset of core rows and imports
the same number of core columns. Pair these arbitrarily to complete
a core permutation. For each exported $i$ with paired column $j$
replace $a_i+b_j$ by $(a_i+1)(5+b_j)/6$. Over all 120 permutations
and 31 nonempty subsets the maximum real part is $760/3<256$,
by \texttt{polygon}. The unexchanged maximum remains $256$ and
\eqref{signed} still gives $320$.
\end{proof}
The padding proves an obstruction to these tests; the positive
polygon theorem is in order five.

\section{Quadratic sums of squares on the spin group}\label{spin}

An even product $q$ of unit vectors represents an element of
$\Spin(n)$ and acts by conjugation as $O\in\SO(n)$. Use the real
coordinates $q_A$ in the even word basis. The following degree is
the degree of each factor before squaring.

\begin{theorem}\label{soscone}
Let $\phi$ on $\SO(n)$ be invariant under $O\mapsto D_1OD_2$ for
diagonal sign matrices with $\det D_1\det D_2=1$. Its pullback to
$\Spin(n)$ is a sum of squares of real polynomials of degree at most
two if and only if
\[
 \phi(O)=\sum_{I,J} c_{I,J}\,m_{I,J}(O),\qquad c_{I,J}\ge0,
\]
including the constant. The identities need hold only on the group.
\end{theorem}
\begin{proof}
On the full Clifford algebra expand
\[
 qXq^{-1}=\sum_{A,B\ \mathrm{even}} q_A q_B\,e_A X e_B^{-1}.
\]
The word actions on the right are pairwise Hilbert--Schmidt
orthogonal. Indeed the product of the adjoint of one with another
is, up to sign, a left and inverse right action by two difference
words. Unequal sets move every word. Equal nonempty even sets act by
conjugation with signs that cancel in pairs upon toggling a generator
of the set. Thus the trace vanishes in both cases. The entries of
the conjugation operator, grade by grade, are precisely the minors
of $O$. Reading off its coefficients proves that every $q_Aq_B$
is a linear combination of minors. Conversely every minor is quadratic
in the spin coordinates.

Average a polynomial square under $q\mapsto-q$. It splits into the
square of a linear form and the square of an even polynomial. The
former is a linear combination of minors and the latter is the square
of such a combination, allowing constants. Now average over the
indicated sign pairs; their action lifts by left and right word
multiplication of the same parity, as in Lemma~\ref{odd}. A minor
transforms by the character of its row and column sets. On this
subgroup two characters agree exactly for identical pairs or
simultaneous complements: the annihilator is generated by the pair
of all-ones words. Complementary minors coincide up to a fixed sign
on $\SO(n)$. Thus the linear-form squares average to nonnegative
constants, and the even-part squares to nonnegative multiples of
individual minor squares summed over characters. Invariance recovers
$\phi$. The converse follows from the quadratic formulas.
\end{proof}

In order five the same degree convention applies in the quaternionic
model. Indeed the generators $e_i e_4$, $0\le i<4$, of the even
algebra may be sent to
\[
 \begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 \begin{pmatrix}0&h\\h&0\end{pmatrix}
       \quad(h=\mathbf i,\mathbf j,\mathbf k).
\]
They anticommute and square to $-1$. Their products give scalar
quaternions, diagonal differences and matrix units, hence the whole
16-dimensional real algebra $M_2(\mathbb H)$. Reversal becomes
adjoint. The spin image in $\mathrm{Sp}(2)$ has the full Lie algebra,
since its ten independent bivectors are skew-adjoint. The latter
group is connected by its transitive action on the first unit column
with connected stabilizer $\mathrm{Sp}(1)$. The identification is
real linear.

\begin{cor}\label{ceiling}
For every $n\ge5$ the real-transition determinant slack
\[
 \max_p\re z_p(a,b)-\re f_O(a,b)
\]
for the data of Proposition~\ref{padding} has no such quadratic-factor
representation. At five this holds on an open set where the slack is
nonnegative for every unitary transition.
\end{cor}
\begin{proof}
The slack is sign invariant. Every permutation table is realized by
a signed permutation in $\SO(n)$. Evaluating on those matrices and
taking the signed average \eqref{signed} gives a nonnegative value
on the cone of Theorem~\ref{soscone}, but $256-320$ on the normalized
slack. The strict separation persists under perturbation and
Theorem~\ref{polygon} applies at five.
\end{proof}

\section{The harmonic block and one-sided weights}\label{harmonic}

Return to order five. Let $X=X(U)$ be the $10$-by-$10$ table of
second minors squared, $M_p=X(p)$, and $M$ the matrix with columns
$\vect M_p$ in row-major order. Let $F_1$ be pair-point incidence,
$(F_1)_{I,i}=\one_{\{i\in I\}}$, and set
\[
 H=\ker F_1\tp,\qquad T=I-F_1(F_1\tp F_1)^{-1}F_1\tp.
\]
The pair space splits orthogonally into the constants, the
four-dimensional complement of the constants in $\im F_1$, and
$H$ of dimension five. Every $M_p$ respects the splitting. Since
$\rank M=42=1+4^2+5^2$, their span is the full block algebra
$\mathcal B$. Their affine span is its slice with constant block one.
Lemma~\ref{transfer} puts $X$ in this slice. The identity
$XF_1=F_1m_1(U)$ determines the entry probabilities $m_1(U)$, and
complementation gives all other orders.

For pairs $I$ write $u_I(a)=a_{I^c}$ and $v_I(a)=a_I$. A change
$E=TET$ leaves the entries fixed. By \eqref{cbin} it changes the
determinant functional on this affine space by
\begin{equation}\label{variation}
 u(a)\tp E v(b)+v(a)\tp E u(b).
\end{equation}

\begin{prop}\label{price}
Even up to an additive constant and affine identities on permutation
data, no nonzero multiple of $W$ is a single determinant functional
$\re(\lambda f_U(a,b))$. This also holds for a real linear functional
of the two coefficients with one eigenvalue free, and in all orders
obtained by padding.
\end{prop}
\begin{proof}
The real matrix of the functional on the $H$ block has column
space in
\[
 S_a=\Span_{\R}\{T\re u(a),T\ima u(a),T\re v(a),T\ima v(a)\},
\]
so has rank at most four. Pure $H$ blocks are available in
$\mathcal B$, so affine ambiguity cannot change this restriction.
In contrast, if $Z=\sum_k e_{L_k}e_{R_k}\tp$, then
$W=\langle Z,X\rangle$ for the Frobenius pairing. The symmetric
matrix $TZT$ has characteristic polynomial
\[
 s^5(s+1/2)(s-1/3)^4 .
\]
Indeed the nullities at $0,-1/2,1/3$ are $5,1,4$ by elimination
(\texttt{harmonic}). Its rank is five.

If $f=Az+B$, then $\re(\alpha A+\beta B)$ is an evaluation at
$z=\alpha/\beta$ with multiplier $\beta$ when $\beta\ne0$; the rank
bound is closed at $\beta=0$. In higher orders restrict to permutations
fixing every added point. Each evaluation then gains only a common
scalar, possibly zero, and the same limit argument applies.
\end{proof}

\subsection{Repairing one face}
Call a transition \emph{one-sided} for $a$ if a probability vector
depending on $U,a$ represents $f_U(a,b)$ simultaneously for all $b$.
We use one dimension left over from the rank bound to construct
such vectors. A slightly more general version allows prescribed
conjugacy in $a$.

Let $C$ be a real pair matrix, $\ell=\min_p\langle C,M_p\rangle$,
and $K$ the columns of $M$ attaining this minimum. Suppose
$\rank K=41$. Write $B=K^+$ for the Moore--Penrose inverse and
$B_j$ for row $j$ reshaped as a pair matrix. Choose a subspace
$H_0\subseteq H$ with basis matrix $Y$ such that $Y\tp C Y$ is
invertible. Set
\[
 G^\natural=Y(Y\tp C Y)^{-1}Y\tp,\quad
 \delta=\langle C,X\rangle-\ell,\quad
 q=B\vect X+d,\qquad d\in\ker K.
\]
Here $\sym(A)=(A+A\tp)/2$.

\begin{theorem}\label{repair}
If each active index satisfies
\begin{equation}\label{forms}
 Y\tp\big(q_j I-\delta\,\sym(B_jG^\natural)\big)Y\succeq0,
\end{equation}
then $U$ is one-sided for every $a$ with $H_0\cap S_a^\perp\ne0$.
In particular $H_0=H$ works for every $a$. Strict forms and a
negative $\delta$ give an open neighborhood with this property
outside $\M_5$.
\end{theorem}
\begin{proof}
Take a real unit vector $h\in H_0\cap S_a^\perp$ and put
$E=h(G^\natural h)\tp$. Then $E=TET$,
$\langle C,E\rangle=h\tp C G^\natural h=1$, and
\eqref{variation} vanishes for every $b$. The corrected table
$X'=X-\delta E$ lies in $\mathcal B$ with constant block one and
functional value $\ell$. In $\mathcal B$ the equation equating
the functional to $\ell$ times the constant block defines a
41-dimensional linear space, since it is nonzero on $E$. This
space equals $\im K$ by rank. Hence $B\vect X'+d$ represents $X'$.
Its entries are $h\tp(q_j I-\delta\,\sym(B_jG^\natural))h$ and
are nonnegative by hypothesis. Its sum is one by the constant
block, proving the assertion. Strict inequalities persist by
continuity.
\end{proof}

\subsection{Three strict certificates}\label{strictforms}
For skew-Hermitian $A$ write $\cay(A)=(I-A)(I+A)^{-1}$. Put
\[
 A=-10\ii D/11,\;
 A'=A-\sum_{j=0}^2 t_j(e_j e_{j+1}\tp-e_{j+1}e_j\tp),\quad
 (t_0,t_1,t_2)=(1/10,-1/20,1/30).
\]
Here $\cay(A)=V_{11/10}$ has diagonal $-179/621$ and off-diagonal
$(200+220\ii D_{ij})/621$. The perturbation $\cay(A')$ has
nonsymmetric pair data. For both use $C=-Z$. For a real example
put $S_{ij}=s_{i-j\bmod5}$, $s=(0,1,0,0,-1)$. Specify a second
functional $C_0$ by the following rows of $90C_0$, extended by
simultaneous cyclic translation of both index sets:
\[
\begin{array}{c|rrrrrrrrrr}
 &01&02&03&04&12&13&14&23&24&34\\ \midrule
01&31&1&-9&31&-19&-29&-4&1&-4&1\\
02&-4&-4&-19&-9&1&1&41&-29&26&-4
\end{array}
\]

\begin{table}[ht]
\caption{Strict one-sided certificates, $H_0=H$, $d=0$ and
$\ell=-1$. The margin is subtracted from $q_j$ in \eqref{forms}.}
\label{escapes}
\centering\small
\begin{tabular}{@{}lcrcr@{}}
\toprule
Transition&$C$&Columns&$-\delta$&Margin\\ \midrule
$\cay(A)$&$-Z$&60&$6161019119/148718980881$&$1/1000$\\
$\cay(A')$&$-Z$&60&$12248863020999135511/302494865923190024489$&$1/10000$\\
$\cay(27S/14)$&$C_0$&42&$102442735/23256759243362$&$1/5000$\\
\bottomrule
\end{tabular}
\end{table}

For each row of Table~\ref{escapes} the active rank is 41 and
$Y\tp C Y$ is invertible. To reproduce the tests, take $Y$ by
elimination on $F_1\tp$, let the columns of $N$ be a basis of
$\ker K$, and form
\[
 B=(K\tp K+NN\tp)^{-1}K\tp .
\]
The routine \texttt{face} checks the four Penrose equations. For
each of the $60+60+42=162$ forms, all five leading principal minors
after subtracting the indicated margin are positive. All entries
and second minors are nonzero, hence so are all minors. The first
two gaps exceed $1/25$. Thus an open subset of $W>26/25$ satisfies
\eqref{mdo} for \emph{all} pairs of spectra. The last row gives an
open subset relative to $\OO(5)$ outside $\M_5$ with the same
one-sided property.

Direct sums preserve this property for unrestricted $a$, by multiplying
weights on block permutations. One can also append a singleton and
mix it with an old row by an arbitrary two-dimensional unitary.
For a minor containing exactly one affected row, at most one input
determinant in the multilinear expansion can be nonzero, according
as the singleton column is present or absent. With both rows the
modulus is unchanged. The new table is therefore a convex mixture
of the old padded table and its row swap. Relabel the fixed $a$ in
the swapped term. Column rotations work in the same way, by relabeling
$b$. Small rotations retain the strict violation of $W\le1$.

\subsection{Real normal frames}\label{frames}
Let $C_p$ consist of $p$ leading diagonal blocks
$2^{-1/2}\left(\begin{smallmatrix}1&1\\ \ii&-\ii\end{smallmatrix}\right)$
and identity elsewhere. A relative orthogonal frame $O$ for real
normal matrices with $p,q$ conjugate pairs gives the transition
$U=C_p^*OC_q$. Put $H_v=I-2vv\tp/(v\tp v)$.

\begin{theorem}\label{framesresult}
For each row of Table~\ref{realframes} there is a relatively open
neighborhood of $O=H_vH_wH_r$ in $\OO(5)$ on which $U$ has no
vanishing minor and $m(U)\notin\M_5$. In rows $(0,0),(1,2),(2,2)$
the transition is one-sided for every complex $a$. In row $(1,1)$
it is one-sided for $a_1=\bar a_0$ and $a_2,a_3,a_4$ real. The
second spectrum $b$ is unrestricted in every row.
\end{theorem}

\begin{table}[ht]
\caption{Real frames. Each digit in a vector column is one coordinate.
The face level is zero.}\label{realframes}
\centering
\begin{tabular}{@{}crrrrc@{}}
\toprule
$(p,q)$&$v$&$w$&$r$&Columns&$-\delta$\\\midrule
$(0,0)$&62697&73649&87852&62&$63510695/4105968689761$\\
$(1,1)$&81214&76265&97915&74&$542634272/194730901875$\\
$(1,2)$&88384&17894&71123&62&$328081631/2146764153856$\\
$(2,2)$&13459&36593&24167&58&$759293/31324170240$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Use the 120 digits $c$ and integer seed $s$ in \texttt{FRAMES}
in the ancillary program. Solve $M\tp\vect C=c$ with free variables
zero in row-major order. The active labels are the zeros in $c$,
in increasing order. In all four cases $\rank K=41$. Set
\[
 d=10^{-7}(I-BK)s.
\]
This correction lies in $\ker K$; the uncorrected vector $B\vect X$
has a negative entry in each example.

Take $H_0=H$ except at $(1,1)$, where $TCT$ has rank three.
There take the fixed space in $H$ of the pair permutation induced
by swapping $0,1$. It has dimension three. The projections of
$u(a),v(a)$ onto this space are real, since conjugating $a$
effects this swap. A unit vector perpendicular to both therefore
exists. In each case $Y\tp C Y$ is invertible on the chosen space.
The routine \texttt{frames} computes the gaps in Table~\ref{realframes}
and checks all leading principal minors in \eqref{forms} strictly
positive with $q_j$ reduced by $10^{-6}$. The calculation uses
unnormalized eigenvectors and divides the squared minors by the
products of the squared column norms on the two sides. In particular
it also checks nonvanishing of the entries and second minors.
Theorem~\ref{repair} applies. Explicit neighborhoods are given by
nonvanishing, $\delta<0$ and the same strict form tests with these
fixed faces and corrections.
\end{proof}

Swapping the lists covers the reverse pair counts. In particular
Asiryan's common-minor conclusion for nonreal spectra in order four
does not extend to order five, even with nonreal pairs on both sides.
The row $(0,0)$ is also a real transition with no conjugacy imposed
on either list.

\section{How many eigenvalues can share weights?}\label{twofree}

\subsection{Common weights and a fixed-spectrum obstruction}
The Fourier matrix of order five has common permutation weights,
as in \cite[Theorem 1.5(3)]{Eriksson}. Give $x\mapsto sx+t$ over
$\FF_5$, $s\ne0$, weight $(5-\sqrt5\,\chi(s))/100$.
The total is one. Two maps realize each pair event and both have
character $\chi(i-j)\chi(k-l)$ for rows $ij$ and columns $kl$.
Their sum is
\[
 \frac{5-\sqrt5\,\chi(i-j)\chi(k-l)}{50}
 =\frac{2-2\cos(2\pi(i-j)(k-l)/5)}{25},
\]
the squared Fourier minor. Pair data suffice by Section~\ref{harmonic}.
Phases leave the table unchanged and permutations relabel it. Thus
Haagerup's classification \cite{Haagerup} covers every normalized
complex Hadamard matrix of order five; see also
\cite[Introduction and discussion after Corollary 2.6]{Szollosi}.

The normalized complex conference matrix
$V_{\sqrt3}=(J-I+\ii\sqrt3D)/4$ has common weights $1/64$ on
the 24 five-cycles and $1/32$ on the 20 permutations of type $(3,2)$.
The 100 pair equations are checked in \texttt{controls}. A real
conference matrix of this order would have two rows with three
overlapping nonzero entries of equal modulus, precluding orthogonality.

In contrast, the reflection $I-2J/n$ has no common weights for
$n\ge5$. All second minors on disjoint row and column pairs vanish.
A supported permutation can therefore move at most three points:
a longer cycle supplies two vertex-disjoint directed edges, as do
two nontrivial cycles. But the expected number moved, from the entry
probabilities, is $4(n-1)/n>3$. The determinant inclusion for
Householder reflections is due to Drury \cite{Householder}.

\begin{prop}\label{fixed}
The transition $V_*$ is not one-sided for $a=(0,1,-1,2,\ii)$.
For the same $a$ and $b=(z,w,1,2,1+\ii)$, a single probability
vector works for all $z,w\in\C$ at $V_*$, and another does so at
$I-2J/5$.
\end{prop}
\begin{proof}
For a polynomial in $b$ let $c_k$ be its square-free coefficients
of degree $k$ in lexicographic subset order. Use the real functional
$\sum_k(r_k\cdot\re c_k+s_k\cdot\ima c_k)$ with the following vectors,
where $0$ denotes an all-zero vector:
\[
\begin{array}{c|l|l}
 k&r_k&s_k\\ \midrule
1&0&(-14,-6,-8,-8,0)\\
2&(9,13,8,0,8,9,0,5,2,-6)&(6,4,7,0,0,6,0,0,0,0)\\
3&(-10,-12,-6,-4,-4,-3,-6,-4,-6,0)&(-6,-6,2,-8,-6,0,0,0,0,0)\\
4&(6,6,-2,0,0)&0
\end{array}
\]
For each permutation the coefficient of $b_J$ is
$\prod_{i:p(i)\notin J}a_i$. The full distribution of the functional is
\[
 \begin{array}{c|rrrrrrr}
 \text{value}&0&3&9&12&15&21&24\\ \midrule
 \text{multiplicity}&52&4&4&48&4&4&4
 \end{array}
\]
On $f_{V_*}$ the coefficient is
$\sum_{|I|=|J|}a_{I^c}m_{I,J}(V_*)$, giving the value $-24/125$.
This separates the coefficient vector from the convex hull.

For the slice, interchange the lists, using $U^*$ as transition.
With this indexing the respective supports are
\[
 (0,13,29,42,50,62,79,86,110),\qquad (0,5,50,62,78,86).
\]
Form columns from the real and imaginary parts of the coefficients
of $1,w,z,zw$, followed by a one for mass. Solving on the two
supports gives positive weights in both cases, with all nine
equations checked by substitution in \texttt{fixed\_spectrum}.
\end{proof}

\subsection{Two coefficients versus four}
For one free variable, pointwise inclusion
$Az+B\in\conv\{A_pz+B_p\}$ for all $z$ is equivalent to inclusion
of the coefficient pair in the corresponding convex hull. Indeed
a strict real separator $\re(\alpha A+\beta B)$ can be perturbed to
have $\beta\ne0$, then evaluated at $\alpha/\beta$. For two free
variables a coefficient functional need not factor this way.

\begin{theorem}\label{two}
In each order $n\ge4$ there exist real orthogonal transitions and
fixed spectral data for which the four complex coefficients of the
two-variable determinant lie outside the permutation coefficient
hull, yet nonnegative weights depending only on the first variable
give \eqref{mdo} for every value of both variables. These properties
hold on a relatively open set of the fixed data and transition.
\end{theorem}
\begin{proof}
Take
\[
 \begin{aligned}
 a&=(z,w,1+\ii/6,(4+\ii)/60,2,\ldots,2),\\
 b&=(-3-4\ii,0,1,2,1+\ii,\ldots,1+\ii).
 \end{aligned}
\]
Divide the determinant and all competitors by $(3+\ii)^{n-4}$.
Start with the orthogonal matrix of \cite[Example 1.3]{Zheng}
\[
 O_4=\frac17
 \begin{pmatrix}
 1&4&4&4\\-4&1&4&-4\\-4&-4&1&4\\-4&4&-4&1
 \end{pmatrix}.
\]
For $n\ge5$ take $O_n=H_v(O_4\oplus I_{n-4})$, where
$v=(1,2,3,5,t)\tp$, $t\in\R^{n-4}$ and $\norm t=2000$.
Simultaneous conjugation by $I_4\oplus R$ rotates $t$ and preserves
both diagonal lists. Taking $t$ to the first spectator axis leaves
a five-dimensional block and a factor $3+\ii$ per remaining
coordinate. Thus there are just two normalized targets. At order five
no entry or second minor vanishes.

Write $f=f_{00}+f_{01}w+f_{10}z+f_{11}zw$ and put
\[
 \Phi(f)=\re\big((188+94\ii)f_{00}+(6+5\ii)f_{01}
                   +(14+9\ii)f_{10}+(11+10\ii)f_{11}\big).
\]
For each core $b_j$ assigned to a spectator, replace it in the core
list by $1+\ii$ and multiply the product by $(2+b_j)/(3+\ii)$.
Permuting these four slots exhausts all normalized competitors,
with the number $d$ of replacements at most $n-4$. The exact minima
are
\[
\begin{array}{c|ccccc}
 d&0&1&2&3&4\\ \midrule
 \min\Phi&1297/40&3691/100&95987/1500&563737/5000&18939531/12500 .
\end{array}
\]
The target values for $n=4$ and $n\ge5$, respectively, are
\[
 \frac{5595503}{172872},\qquad
 \frac{63985304971449890909}{1975718525947813080},
\]
both below $1297/40$. In \texttt{two\_free} the coefficients are
computed as principal minors of the constant matrix by deleting
neither variable index, the $w$ index, the $z$ index, or both.
The unreplaced competitors already have real affine dimension eight.
The matrix of $\Phi$ has nonzero determinant, so this functional
cannot be an evaluation even modulo affine relations.

Now let $f_p$ denote the 24 unreplaced competitors. There are positive
rational numbers $c_{pj}$ on the support below such that
\begin{equation}\label{linearweights}
 \sum_{p,j} c_{pj}|\ell_j(z)|^2(f_p(z,w)-f(z,w))=0 .
\end{equation}
The forms, numbered from zero, are $1,z$, followed by
$1+(s+\ii t)z$ for $(s,t)\in\{-1,0,1\}^2\setminus\{(0,0)\}$
in lexicographic order. Number the permutations of four labels from
zero. The codes $10p+j$ are
\[
\begin{gathered}
7,27,29,31,33,70,71,77,95,99,107,114,120,123,129,\\
130,139,174,178,180,185,200,222,231,235 .
\end{gathered}
\]
Expand each column in independent $z,\bar z,w$, using the twelve
monomials $z^r\bar z^s w^k$ with $0\le r\le2$, $0\le s,k\le1$.
Take real and imaginary parts and append a one. With right side the
last unit vector, both $25$-by-$25$ systems are nonsingular and all
solution entries exceed $1/10000$ (\texttt{sos}). The total weight
is positive for every $z$ since the constant form occurs. Normalize
to obtain the assertion.

For each fixed $n$, retain the 24 permutations fixing all spectators
individually. The two strict conditions, separation and positivity
of the unique solution, survive small perturbations of the transition
and fixed spectral data by continuity. The spectator values may in
particular be made distinct.
\end{proof}

\section{Positive polynomial weights}\label{poly}

Fix the transition and all but two eigenvalues $z,w$ of the same
list. Homogenize $z=u_1/u_0$, $u\in\C^2$. The two coefficients of
$1,w$, after multiplication by $u_0$, are $Fu$ for a complex
$2$-by-$2$ matrix $F$ and similarly $F_pu$ for each permutation.
Set $N=n!$, $F_{\rm av}=N^{-1}\sum_p F_p$ and
$F_\epsilon=(1-\epsilon)F+\epsilon F_{\rm av}$.

\begin{theorem}\label{equiv}
Suppose the real affine span of $\{F_pu\}_p$ is $\C^2$ for every
$u\ne0$. Then \eqref{mdo} holds for all $z,w$ if and only if for
each $0<\epsilon<1$ there are an integer $m\ge0$ and positive
definite Hermitian operators $H_p$ on $\Sym^m\C^2$ such that
\begin{equation}\label{polyweights}
 \sum_p \langle u^{\otimes m},H_p u^{\otimes m}\rangle
                      (F_p-F_\epsilon)u=0
 \qquad\text{identically in }u .
\end{equation}
\end{theorem}
\begin{proof}
Normalizing the weights and letting $\epsilon\downarrow0$ proves
sufficiency. Conversely, one-variable separation in $w$ gives
$Fu\in\conv\{F_pu\}$ for each $u_0\ne0$, and compactness of the
simplex gives the missing projective point. On the unit sphere
choose measurable probability vectors $p(u)$ representing
$F_\epsilon u$ with all entries at least $\epsilon/N$. Indeed,
try the affinely independent supports for $Fu$ in a fixed order,
taking the first nonnegative solution, then mix with uniform mass.
The tests of independence and nonnegativity are Borel, and a
minimal support is affinely independent.

Let $A=A(u)$ be the real $4$-by-$N$ matrix of columns
$(F_p-F_\epsilon)u$ in real coordinates. Write
\[
 g=\det(AA\tp),\qquad R=gI-A\tp\adj(AA\tp)A,\qquad
 \lambda=\min_{\norm u=1}g(u)>0.
\]
The strict minimum uses the span hypothesis. We have $AR=0$ and
$R(u)p(u)=g(u)p(u)$. The entries of $R$ are homogeneous of total
degree eight and invariant under common phase, which acts by
simultaneous real rotations on the outputs. Hence they have
bidegree $(4,4)$. Write each as
$\langle u^{\otimes4},C_{ij}u^{\otimes4}\rangle$ with $C_{ij}$
Hermitian; take $L\ge\max_{ij}\norm{C_{ij}}_{\rm op}$.

With $\mu$ uniform probability on the unit sphere, set
\[
 h_i(u)=\int |\langle u,v\rangle|^{2d}(R(u)p(v))_i\,d\mu(v).
\]
This gives the required identity by $AR=0$. We claim the Gram
operators of $h_i$ are positive definite for $m=d+4$ whenever
\begin{equation}\label{degree}
 \frac{4L\sqrt{d+5}}{d+1}<\frac{\lambda\epsilon}{N}.
\end{equation}
Indeed put $C_i(v)=\sum_j p_j(v)C_{ij}$. The Gram operator is the
compression to symmetric tensors of the average of
$(v^{\otimes d})(v^{\otimes d})^*\otimes C_i(v)$.
For a unit symmetric tensor of degree $d+4$, denote its contraction
against $v^{\otimes d}$ by $y_v$ and the projection of $y_v$ onto
$\C v^{\otimes4}$ by $z_v$. Then
\[
 \int\norm{y_v}^2\,d\mu=\frac1{d+1},\qquad
 \int\norm{z_v}^2\,d\mu=\frac1{d+5}.
\]
To see this, the mean projector onto $v^{\otimes j}$ is the identity
on the symmetric subspace divided by $j+1$. In the normalized monomial
basis, phases kill cross terms and each diagonal is
$\binom jk\int_0^1 t^k(1-t)^{j-k}\,dt=1/(j+1)$: $|v_1|^2$ is
uniform by normalizing two independent complex Gaussians, whose
squared radii are independent exponentials.

The quadratic form of $C_i(v)$ on $z_v$ is at least
$(\lambda\epsilon/N)\norm{z_v}^2$, by the identity for $R(v)p(v)$.
Replacing $z_v$ by $y_v$ costs at most
$2L\norm{y_v-z_v}\norm{y_v}$ pointwise. By orthogonality and
Cauchy--Schwarz the integrated loss is at most
$4L/((d+1)\sqrt{d+5})$. This is less than the integrated gain
$\lambda\epsilon/(N(d+5))$ by \eqref{degree}.
\end{proof}

The span hypothesis is generic for $n\ge5$. For fixed distinct
assigned columns $i,j$ in the first two positions, the product of
the remaining factors generically takes three noncollinear values.
Indeed three remaining fixed entries $0,1,2$ and assigned entries
$0,1,\ii$ give $0,2+2\ii,3\ii$ under cyclic assignments, with the
other factors chosen nonzero. This witnesses a nonzero real polynomial
condition for each of finitely many ordered pairs. Take the $b_j$
distinct. For any $j$ and $u\ne0$ some $i\ne j$ has
$u_1+b_i u_0\ne0$. The affine span then contains the complex line
through $(b_j,1)$ by variation of the tail products. Two different
$j$ suffice. Density would thus extend a universal inclusion proof;
the converse construction for a fixed input uses the stated rank
hypothesis.

Theorem~\ref{repair} gives degree-zero examples without any genericity:
take the two free slots in $b$ with $a$ fixed. The repaired weights
are constant on the slice. Mixing them with $\epsilon/N$ on every
permutation gives strictly positive degree-zero weights for
$F_\epsilon$. Multiplication by $\norm u^2$ raises the degree to one.

\begin{prop}\label{pauli}
For abstract rank-one competitors $F_p$ there is no uniform degree
bound based only on pointwise convex inclusions. For each $m\ge1$
one can have $Fu\in\conv\{F_pu\}$ for all $u$ with no nonzero
collection of positive semidefinite weights of degree $m$ in
\eqref{polyweights}, even for all sufficiently small damping.
\end{prop}
\begin{proof}
Use the Pauli matrices
\[
 \sigma=\left(
 \begin{pmatrix}0&1\\1&0\end{pmatrix},
 \begin{pmatrix}0&-\ii\\ \ii&0\end{pmatrix},
 \begin{pmatrix}1&0\\0&-1\end{pmatrix}\right).
\]
Take $F=I_2$, $1<r<1+2/m$, and finitely many real unit directions
$a$ with $\conv\{ra\}$ containing the unit ball. Such a set follows
from a finite cover by caps $x\cdot a>1/r$. For each $a$ choose a
perpendicular unit vector $b$ and use $K_{a,\pm}=r(a\pm\ii b)\cdot
\sigma$. These matrices are nonzero of square zero, hence rank one.
For unit $u$, the vector $s=(u^*\sigma_j u)_j$ has length one and
$(s\cdot\sigma)u=u$, by $2uu^*-I=s\cdot\sigma$. Averaging the two
signs and using the ball containment proves the inclusions.

At $\epsilon=0$, multiply \eqref{polyweights} by $u^*$, take real
parts and integrate. Each weight pairs, up to a common sign, with
\[
 \int(1-r u^*(a\cdot\sigma)u)
       (u^{\otimes m})(u^{\otimes m})^*\,d\mu(u).
\]
In an eigenbasis of $a\cdot\sigma$ the same beta integrals give
eigenvalues $(1-r(2k-m)/(m+2))/(m+1)>0$ for $0\le k\le m$.
The pairings cannot sum to zero unless all weights vanish. Strict
positivity persists for small damping. Multiplication by powers of
$\norm u^2$ excludes lower degrees as well. For $m=1$ the six signed
coordinate directions and $r=2$ give inradius $2/\sqrt3$ and least
eigenvalue $1/6$.
\end{proof}
The permutation competitors have shared assignment products in
addition to rank one. The degree needed for those products is a
separate question.

\section{Real normal matrices near real spectra}\label{stable}

We now vary the spectra while allowing every real relative frame.
A double real center can split into a conjugate pair on its own
scale. The useful quantity will be a product of two splitting
amplitudes, rather than a power of the largest one.

\begin{theorem}\label{stability}
Let $x,y\in[-1,1]^n$, $n\ge2$, have multiplicities at most two
within each list. Assume $x_i+y_j\ne0$ for all $i,j$. Let $g$ be
the minimum of one, the numbers $|x_i+y_j|$, and all nonzero
within-list gaps in either list. Put
\begin{equation}\label{radius}
 C=n!(4n)^n(2n)^3,\qquad
 \tau_0=\frac{g^{n+1}}{16(n+1)C}.
\end{equation}
Replace each double center $c,c$ independently by $c+\ii t_r,c-\ii t_r$
with $|t_r|\le\tau_0$. Every pair of real normal matrices with the
resulting spectra satisfies \eqref{mdo}.
\end{theorem}

\begin{proof}
The symmetric and skew parts of a real normal matrix commute.
Diagonalizing the symmetric part orthogonally confines the skew
part to the double planes. We are therefore considering
\[
 F_t(O)=\det\big(X+K+O(Y+L)O\tp\big),\qquad
 X=D_x,\quad Y=D_y,\quad O\in\OO(n),
\]
where the skew blocks of $K,L$ are
$t_r\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
Write $\tau=\max_r|t_r|$, zero for an empty list. The determinant
is real and the set of permutation products is conjugation invariant.
The real part of each product belongs to its convex hull by averaging
with its conjugate. It is enough to prove, for each $\rho=\pm1$,
\begin{equation}\label{support}
 \max_O\rho F_t(O)\le\max_p\rho\re z_p .
\end{equation}

\medskip\noindent\textit{Locating a maximizer.}
At zero splitting both extrema are permutation values, as in
Fiedler's theorem \cite{Fiedler}. Here is a direct argument.
At a nonzero extremum differentiation in every skew direction gives
$[OYO\tp,(X+OYO\tp)^{-1}]=0$, hence simultaneous diagonalization.
If permutation products have both signs, neither extremum is zero.
Otherwise every two-by-two sign product in the array $x_i+y_j$ is
positive, by comparing assignments that differ by a transposition.
Rows of signs agree up to sign. When $y$ is sorted, opposite rows
can occur only if both are constant. Thus each row has constant
sign or each column has constant sign. In the first case the ordered
eigenvalues of $X+OYO\tp$ lie in
$[x_{(i)}+\min y,x_{(i)}+\max y]$ by the min--max principle, excluding
zero. The other case interchanges $X,Y$. In particular both endpoint
magnitudes are at least $g^n$.

The sum of absolute coefficients in $t$ of $F_t$, or of any mixed
derivative of order at most three along products of rotations with
unit Frobenius generators, is bounded by $C$. In fact the constant
matrix has operator norm at most two and there are at most $n$
skew coefficients, each of operator norm at most one. Each entry
thus has coefficient sum at most $n+2\le4n$. Each differentiation
of the conjugated part costs a factor at most two by the commutator
bound, and the determinant product rule assigns a derivative to one
of $n$ entries. The same bound covers the undifferentiated permutation
products. Transposition gives $F_t=F_{-t}$. Thus the function and
all the indicated derivatives differ from their zero-splitting values
by at most $C\tau^2$.

Fix a maximizer $O_*$ of $\rho F_t$. Comparing with the former
maximizer gives
$|F_0(O_*)|\ge g^n-2C\tau^2\ge g^n/2$.
Set $B=O_*YO_*\tp$ and $M=X+B$. By stationarity of $F_t$ and
the determinant derivative at $t=0$,
\[
 \norm{[B,M^{-1}]}_F\le 2C\tau^2/g^n,\qquad
 \norm{[X,B]}_F\le 8C\tau^2/g^n ,
\]
where the second bound uses $\norm M_{\rm op}\le2$ on both sides
of the first commutator. Delete entries of $B$ between distinct
$X$-centers to form $B_d$. Then
\[
 d=\norm{B-B_d}_F\le 8C\tau^2/g^{n+1}.
\]
Diagonalize $B_d$ inside the $X$-blocks and replace its ordered
eigenvalues by those of $B$. Each changes by at most $d$ by the
min--max principle, so the resulting $B'$ commutes with $X$ and
$\norm{B-B'}_F\le(1+\sqrt n)d$.

One can choose a frame $O'$ with $O'Y(O')\tp=B'$ and
\[
 \norm{O_*-O'}_F\le\sqrt2\,\norm{B-B'}_F/g.
\]
Indeed, in eigenframes of $B,B'$ the sum of squared overlaps between
different centers is at most $\norm{B-B'}_F^2/g^2$, by expanding
the square. Within equal-center blocks choose rotations by singular
value decomposition. The squared frame distance is then
$2\sum_i(1-\sigma_i)$ for the singular values of the diagonal overlap
blocks. Use $1-\sigma_i\le1-\sigma_i^2$ and sum.

Choose a closest commuting frame $O_0$ in logarithmic distance. More
precisely, minimize $\norm{\log(O_*O_0\tp)}_F$ over commuting frames
at chord distance at most one from $O_*$. In this compact set the
principal logarithm exists and its norm lies between the chord
length and twice that length by the rotation angle formula. With
$O_*=\exp(Z)O_0$ we obtain
\begin{equation}\label{theta}
 \theta=\norm Z_F\le 2\norm{O_*-O'}_F
          \le 32(n+1)C\tau^2/g^{n+2}<1.
\end{equation}
Thus $O'$ is admissible and the minimum is interior to the chord
constraint. Under a tangent motion $e^{sH}O_0$, differentiation
of $-\tr\big(\log(e^Z e^{-sH})^2\big)$ at zero gives $2\tr(ZH)$
by cyclicity. Consequently $Z$ is perpendicular to rotations inside
each $X$-block and each $O_0YO_0\tp$-block. In a simultaneous diagonal
basis $Z_{ij}$ can be nonzero only if \emph{both} centers differ.

\medskip\noindent\textit{Controlling the gain from rotation.}
Relabel the assigned centers in this basis and set $s_i=x_i+y_i$,
$p_0=\prod_i s_i$. Let $p_{ij}$ be the product after swapping the
two assigned $y$'s. The zero-splitting second derivative of
$\rho F_0(e^{sH}O_0)$ at zero equals
\begin{equation}\label{hessian}
 2\sum_{i<j} H_{ij}^2\,\rho(p_{ij}-p_0).
\end{equation}
A coordinate rotation interpolates the two products by squared sine;
mixed terms vanish by simultaneous diagonal signs. When both centers
differ, the two gaps times the other $n-2$ factors give
$|p_{ij}-p_0|\ge g^n$. For unit Frobenius generators the change of
the second derivative between \eqref{hessian} and any point of the
path $e^{u Z}O_0$, $0\le u\le1$, at splitting $t$, is at most
$C(\tau^2+\theta)<g^n/2$. This uses the mixed third derivative
along $e^{sH}e^{u Z}O_0$ and \eqref{theta}; indeed
$C\theta\le g^n/(8(n+1))$ by \eqref{radius}.
A positive coefficient in any such coordinate direction would give
positive second derivative at $O_*$ for a normalized coordinate
rotation, a contradiction. Hence if $\theta>0$ the actual second
derivative in the unit direction $Z/\theta$ is at most $-g^n/2$
along the whole path.

In the simultaneous basis each double plane is a pair of coordinates,
with its skew orientation determined up to sign. Call a plane
\emph{matched} if it is also a double plane on the other side.
Among all remaining planes define
\[
 \eta=\max_{r\ne s\ {\rm unmatched}}|t_r t_s|,
\]
with value zero for fewer than two planes. If at most one unmatched
amplitude is nonzero, $O_0$ is stationary for $F_t$. Indeed the two
summands decompose into common singleton and two-dimensional blocks.
An off-block variation has zero determinant derivative, and on each
two-plane at least one summand is scalar plus skew and commutes with
every plane rotation. This includes a plane meeting a zero-amplitude
plane on a single coordinate.

It follows, by setting all but one unmatched variable to zero in turn,
that every first-derivative monomial at $O_0$ contains two distinct
unmatched variables. The gradient norm is at most $C\eta$. Taylor's
inequality, maximizing $C\eta\theta-g^n\theta^2/4$, gives
\begin{equation}\label{gain}
 \rho F_t(O_*)\le \rho F_t(O_0)+C^2\eta^2/g^n .
\end{equation}

\medskip\noindent\textit{The gain from choosing signs.}
On each matched plane assign the conjugate eigenvalues so that their
two factors multiply to the actual block determinant, using the
relative skew orientations. Give each unmatched plane an independent
uniform sign $\epsilon_r$, adding $+\ii\epsilon_r t_r$ at one endpoint
and $-\ii\epsilon_r t_r$ at the other. These choices are genuine
assignments after row relabeling. Let $P(\epsilon)$ be the real part
of the product. Its mean equals $F_t(O_0)$ if at most one unmatched
amplitude is nonzero, by the same block calculation. There is no
mixed discrepancy in degree two: the mixed signs average to zero
and two distinct unmatched skew blocks cannot supply the two entries
of a transposition. Both polynomials are even under global reversal
of $t$. Each remaining discrepancy thus has degree at least four and
contains two unmatched variables, giving
\[
 |\EE P-F_t(O_0)|\le 2C\eta\tau^2 .
\]

Suppose $\eta>0$ and choose $r,s$ attaining it. The coefficient of
$t_rt_s$ in $\EE(\epsilon_r\epsilon_s P)$ has modulus at least
$g^{n-2}$. For disjoint pairs $(i,j),(k,l)$ its modulus is
\[
 |s_i-s_j|\,|s_k-s_l|\prod_{h\notin\{i,j,k,l\}}|s_h|.
\]
The opposite centers differ within each unmatched pair. For pairs
meeting at $i$, relabel so $x_i=x_j$ and $y_i=y_k$. Up to sign the
coefficient is
\[
 (s_j+s_k-s_i)\prod_{h\notin\{i,j,k\}}s_h
       =(x_k+y_j)\prod_{h\notin\{i,j,k\}}s_h .
\]
Here one needs the hypothesis even for unassigned cross-sums. Higher
terms of this signed average contain both variables and have degree
at least four, so their total costs at most $C\eta\tau^2$.

Conditioning on either value of $\epsilon_r\epsilon_s$ now yields
\[
 \max_\epsilon\rho P(\epsilon)
 \ge\rho\EE P+|\EE(\epsilon_r\epsilon_s P)|
 \ge\rho F_t(O_0)+\eta(g^{n-2}-3C\tau^2).
\]
This dominates \eqref{gain}, since $\eta\le\tau^2$ and
$(3C+C^2/g^n)\tau^2<g^n$ by \eqref{radius}. For $\eta=0$,
\eqref{gain} and the exact sign average suffice. This proves
\eqref{support} for both signs.
\end{proof}

A common rescaling of the lists can be made before applying the
theorem. For example, take $x=(5,5,3,3,-4)/5$ and
$y=(2,2,0,0,-2)/5$. Here $g=1/5$. Splitting all four planes by the
same nonzero amount below the radius gives two spectra off generalized
circles: in each list the circle through the pairs misses the singleton.
The theorem permits arbitrarily unequal splitting scales as well.

\section{Remaining questions}
The five-minor functional separates orthogonal from unitary data but
does not give a determinant separator. At $V_*$ even a fixed spectrum
can obstruct common weights, while particular two-variable slices
have such weights. Whether \eqref{mdo} holds at $V_*$ for every pair
of spectra remains open. So do the unrestricted conjecture in orders
$n\ge5$, the general real-transition problem in order five with
complex spectra, and the real normal problem in order five beyond
the hypotheses proved here.

\appendix
\section{An integer certificate for the vertical edge}\label{vertical}

Let $E_t$ be event number $t$ as in Section~\ref{spectral}.
For a tuple $T$ put $E_T=1-\sum_{t\in T}E_t$. On every unitary
of order five at \eqref{example} the following equality holds:
\[
 13(256-\re f_U)=8\sum_T c_T E_T(U).
\]
The two halves of the table give the 40 terms, read down the left
and then down the right. The first twelve are individual events,
the next seventeen are orbit 3 slacks and the last eleven are orbit 5
slacks. For instance $E_7=\ev{01}{23}$, since $23$ is pair number
seven. The equality can be checked on permutations alone by
Lemma~\ref{transfer}; each summand on the right is nonnegative by
Theorem~\ref{classification}.

\begin{center}
\small
\begin{tabular}{@{}lr@{\qquad\qquad}lr@{}}
\toprule
$T$&$c_T$&$T$&$c_T$\\\midrule
$0$&2534&$(19,29,74,101,102)$&16\\
$7$&16&$(20,39,99,120,121)$&586\\
$10$&126&$(29,47,48,102,117)$&66\\
$21$&81&$(30,52,55,103,123)$&10\\
$22$&32&$(31,32,47,105,110)$&48\\
$23$&312&$(40,68,88,120,121)$&508\\
$39$&128&$(47,63,87,110,114)$&104\\
$45$&55&$(50,69,99,120,121)$&306\\
$46$&296&$(67,71,72,105,120)$&8\\
$89$&726&$(1,11,39,94,120)$&96\\
$92$&114&$(1,16,19,93,110)$&16\\
$98$&530&$(1,82,83,94,112)$&50\\
$(1,3,88,110,120)$&312&$(5,25,38,82,121)$&12\\
$(5,6,99,116,121)$&312&$(13,43,75,91,119)$&4\\
$(5,94,97,102,107)$&56&$(13,43,84,99,120)$&2\\
$(6,27,56,107,108)$&34&$(13,47,60,73,109)$&66\\
$(6,27,57,116,119)$&2&$(14,57,58,60,116)$&28\\
$(13,51,58,102,112)$&42&$(22,47,49,60,110)$&38\\
$(14,56,58,104,114)$&6&$(30,60,75,88,110)$&42\\
$(17,19,58,108,118)$&380&$(36,40,78,79,116)$&36\\
\bottomrule
\end{tabular}
\end{center}

\end{document}